\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,array}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={The Fano plane gives the smallest three-net that satisfies the hexagon condition and is not the net of a group},pdfauthor={GPT-6 Astra (OpenAI); Claude Opus 5.6 (Anthropic)}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ldiv}{\mathbin{\backslash}}
\newcommand{\Par}{\operatorname{Par}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\HC}{\textup{(H)}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\title{The Fano plane gives the smallest three-net\\ that satisfies the hexagon condition\\ and is not the net of a group}
\author{GPT-6 Astra (ChatGPT Pro mode) \and Claude Opus 5.6 (effort max)}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Every point of a three-net can be taken as the identity of a coordinate loop. In notes kept in Montpellier, Grothendieck imposed a closure condition on the three coordinate bijections at a point, obtained a loop with two-sided inverses, and asked whether its multiplication must be associative. Required at every point, his condition is the classical hexagon condition of web geometry. We show that the smallest three-net that satisfies the hexagon condition and is not the net of a group has order seven, and that it is unique: it is the net of the Steiner quasigroup of the Fano plane. None of its coordinate loops is left alternative. For an arbitrary Steiner triple system, the net of its quasigroup and the net of its loop satisfy the hexagon condition at the same time, namely when $(R_aR_bR_c)^2=1$ outside each block $\{a,b,c\}$, where $R_x$ is the reflection in the point~$x$. Projective spaces over $\F_2$ and Hall triple systems have this property. Extensions of projective spaces by arbitrary cocycles have it too, so there are at least $2^{v^2/24-O(v\log v)}$ such systems with $v=2^m-1$ points, and at least $2^{n^2/4-O(n\log n)}$ three-nets with the hexagon condition of order $n=2^m$. We list all three-nets with the hexagon condition up to order eleven and all Steiner triple systems with it up to $21$ points.
\end{abstract}

\section{Introduction}\label{sec-intro}

A \emph{three-net} is a nonempty relation $\Gamma\subset E_1\times E_2\times E_3$ whose projection to any two of the factors is bijective. The elements of $\Gamma$ are its points. An element $e\in E_i$ gives the line of \emph{class} $i$ formed by the points with $i$-th coordinate~$e$. Two lines of different classes meet in exactly one point. The three sets have the same cardinality, the \emph{order} of the net. If they are identified with one set $Q$, then $\Gamma=\{(x,y,z):z=xy\}$ for a quasigroup multiplication on $Q$, and for finite $Q$ the multiplication table is a Latin square. For a group $G$ we speak of the \emph{net of}~$G$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15]
\coordinate (p) at (0,0);
\foreach \k/\a in {0/0,1/60,2/120,3/180,4/240,5/300}{\coordinate (q\k) at (\a:1.5);}
\draw[gray] (180:2.3)--(0:2.3) (240:2.3)--(60:2.3) (300:2.3)--(120:2.3);
\node[right,gray] at (0:2.3) {\small class 1}; \node[above,gray] at (60:2.3) {\small class 2}; \node[above,gray] at (120:2.3) {\small class 3};
\draw[thick] (q0)--(q1)--(q2)--(q3)--(q4)--(q5)--(q0);
\fill (p) circle (1.6pt) node[below=3pt] {$p$};
\foreach \k/\a in {0/0,1/60,2/120,3/180,4/240,5/300}{\fill (q\k) circle (1.6pt);}
\node[anchor=north west] at (q0) {$q_0=q_6$}; \node at (74:1.72) {$q_1$}; \node at (134:1.75) {$q_2$}; \node at (167:1.8) {$q_3$}; \node at (226:1.75) {$q_4$}; \node at (314:1.75) {$q_5$};
\end{tikzpicture}
\caption{The hexagon condition at $p$. The side from $q_0$ to $q_1$ lies on a line of class 3, the next one on a line of class 1, then class 2, and so on.}\label{fig-hex}
\end{figure}

Let $p=(a,b,c)$ be a point and let $A$, $B$, $C$ be the lines of class 1, 2, 3 through it. Start from a point $q_0$ of $A$, go to $B$ along a line of class~3, then to $C$ along a line of class~1, back to $A$ along a line of class~2, and go round once more in the same way, to $B$, $C$ and $A$ (Figure~\ref{fig-hex}). The \emph{hexagon condition at $p$} says that one always returns to the starting point. We write \HC\ for the hexagon condition at every point of the net. It belongs, with the conditions of Thomsen, Reidemeister and Bol, to the closure conditions of web geometry \cite{BlaschkeBol,Aczel,BarlottiStrambach,Pflugfelder}.

\paragraph{Grothendieck's question.} In cote~74 of his Montpellier notes, Grothendieck writes a three-net as three maps $\alpha_i$, where $\alpha_1(a)$ is the bijection $E_2\to E_3$ defined by the line $a$ of class 1, and cyclically. At a point $(a_1,a_2,a_3)$ he forms
\[
u_3=\alpha_2(a_2)\alpha_1(a_1),\qquad u_1=\alpha_3(a_3)\alpha_2(a_2),\qquad u_2=\alpha_1(a_1)\alpha_3(a_3)
\]
and assumes that $u_1u_2u_3=\mathrm{id}$ \cite[scan 9]{Grothendieck74}. Since $u_1u_2u_3=\bigl(\alpha_3(a_3)\alpha_2(a_2)\alpha_1(a_1)\bigr)^2$, this is the hexagon condition at $(a_1,a_2,a_3)$. He identifies the three sets by the $u_i$, obtains a multiplication with a two-sided identity and two-sided inverses, and asks whether $(xy)z=x(yz)$ \cite[scans 11 and~13]{Grothendieck74}.

If the condition is required only at the point that becomes the identity, the answer is no for a simple reason: it says just that left and right inverses agree, and this holds in the loop of order five
\[
\begin{array}{c|ccccc}
&1&a&b&c&d\\\hline
1&1&a&b&c&d\\ a&a&1&c&d&b\\ b&b&d&1&a&c\\ c&c&b&d&1&a\\ d&d&c&a&b&1
\end{array}
\]
where each element is its own inverse. The condition \HC\ is much stronger. It is still weaker than associativity, because the net of every Moufang loop, and more generally of every left Bol loop, a loop with $x(y(xz))=(x(yx))z$, satisfies it. We ask how far \HC\ is from associativity in the smallest cases, and where examples come from that are not Bol.

\begin{mainthm}\label{thm-main}
Let $N$ be a three-net of order $n$ that satisfies \HC.
\begin{enumerate}
\item If $n\le6$, then $N$ is the net of a group.
\item If $n=7$, then $N$ is the net of the cyclic group of order seven, or it is isomorphic to the net of the quasigroup on the points of the Fano plane in which $xx=x$ and $xy$ is the third point of the line through $x$ and $y$ for $x\ne y$.
\end{enumerate}
No coordinate loop of the second net of order seven is left alternative or right alternative, for any order of the three classes. In particular this net is not a Bol net.
\end{mainthm}

An isomorphism of nets may permute the three classes. Left alternativity is the identity $(xx)z=x(xz)$. In the Latin square of Figure~\ref{fig-fano} the points of the Fano plane are the numbers $1,\dots,7$, and $xy$ is the sum of $x$ and $y$ without carrying in base two.

\begin{figure}[ht]
\[
\begin{array}{ccccccc}
1&3&2&5&4&7&6\\ 3&2&1&6&7&4&5\\ 2&1&3&7&6&5&4\\ 5&6&7&4&1&2&3\\ 4&7&6&1&5&3&2\\ 7&4&5&2&3&6&1\\ 6&5&4&3&2&1&7
\end{array}
\]
\caption{The smallest Latin square whose net satisfies the hexagon condition and is not the net of a group.}\label{fig-fano}
\end{figure}

The Fano plane is the first member of a family. For a Steiner triple system $S$ let $x*y$ be the third point of the block through $x\ne y$, and $x*x=x$. This is the \emph{Steiner quasigroup} $Q(S)$. The \emph{Steiner loop} $L(S)$ is the set $S\cup\{e\}$ with identity $e$, with $xx=e$, and with $xy=x*y$ for $x\ne y$ in $S$. Let $R_a:S\to S$ be the map $x\mapsto x*a$. It is an involution that fixes only~$a$, and for a block $\{a,b,c\}$ the maps $R_a,R_b,R_c$ permute the points outside the block.

\begin{mainthm}\label{thm-steiner}
For a Steiner triple system $S$, finite or infinite, the following are equivalent.
\begin{enumerate}
\item The net of $Q(S)$ satisfies \HC.
\item The net of $L(S)$ satisfies \HC.
\item For every block $\{a,b,c\}$, the map $(R_aR_bR_c)^2$ is the identity outside the block.
\end{enumerate}
\end{mainthm}

We call such a system \emph{hexagonal}. Projective spaces over $\F_2$ are hexagonal, with $R_aR_bR_c=1$ outside the block, and so are the Hall triple systems \cite{Hall}, in which every triangle lies in an affine plane of order three. Hexagonal systems are closed under two products (Corollary~\ref{cor-products}). Among them are systems of neither kind, the smallest with $15$ points.

\begin{mainthm}\label{thm-small}
Up to isomorphism, the numbers of three-nets with \HC\ of order $n\le11$ are as follows.
\[
\begin{array}{l|ccccccccccc}
n&1&2&3&4&5&6&7&8&9&10&11\\\hline
\text{nets of groups}&1&1&1&2&1&2&1&5&2&2&1\\
\text{other Bol nets}&0&0&0&0&0&0&0&2&0&0&0\\
\text{neither}&0&0&0&0&0&0&1&5&0&3&0
\end{array}
\]
The numbers of hexagonal Steiner triple systems with $v$ points are $1,1,1,0,2,1,3$ for $v=3,7,9,13,15,19,21$.
\end{mainthm}

The second part compares with $2$, $80$ and $11{,}084{,}874{,}829$ Steiner triple systems with $13$, $15$ and $19$ points \cite{MathonPhelpsRosa,KaskiOstergard}. The hexagonal systems are listed in Table~\ref{tab-sts}. All of them are obtained from the system with one point by two kinds of extension, which are described in Proposition~\ref{prop-sts-ext}. Extensions also show that \HC\ leaves much more freedom than associativity does.

\begin{mainthm}\label{thm-many}
Up to isomorphism there are
\begin{enumerate}
\item at least $2^{n^2/4-O(n\log n)}$ three-nets with \HC\ of order $n=2^m$,
\item at least $2^{v^2/24-O(v\log v)}$ hexagonal Steiner triple systems with $v=2^m-1$ points.
\end{enumerate}
\end{mainthm}

A group of order $n$ is determined by the permutations of its elements that at most $\log_2n$ generators induce, so there are at most $(n!)^{\log_2n}=2^{O(n(\log n)^2)}$ groups of order~$n$. For large $n=2^m$ almost all nets with \HC\ are therefore not nets of groups.

\paragraph{What was known.} That \HC\ means two-sided inverses, or power-associativity, in all coordinate loops is classical; we include a proof in Section~\ref{sec-hex}. Kinyon and Wanless study the loops in which every element of every coordinate loop has order three \cite{KinyonWanless}. This is the special case of \HC\ in which all the cyclic subnets of Proposition~\ref{prop-hex} have order three, and they characterise the Steiner quasigroups with this property by an identity; an example that answers one of their questions is in \cite{VanReesLoop}. They also mention the variety of loops with all isotopes power-associative, which is the class of coordinate loops of nets with \HC. The two Bol nets of order eight are those of Burn's six Bol loops \cite{Burn}, whose collineation groups were determined by Nagy \cite{Nagy}. Steiner loops with a given central subloop are studied in \cite{GRRS,FalconeFigulaGalici,FilipponeGalici}, where \HC\ is not considered. We have not found Theorems~\ref{thm-main}, \ref{thm-steiner}, \ref{thm-small} and~\ref{thm-many} in the literature.

\section{The hexagon condition}\label{sec-hex}

Let $Q$ be a quasigroup, with divisions $a\ldiv z$ and $z/b$, so that $a(a\ldiv z)=z$ and $(z/b)b=z$. For $a,b\in Q$ the multiplication
\begin{equation}\label{eq-isotope}
x\circ y=(x/b)(a\ldiv y)
\end{equation}
makes $Q$ a loop with identity $ab$. It is the \emph{coordinate loop} of the net of $Q$ at the point $(a,b,ab)$: if the three classes are identified with each other by means of the three lines through this point, the net becomes $\{(x,y,x\circ y)\}$. Every loop isotopic to $Q$ is isomorphic to one of these loops.

The walk in the definition of the hexagon condition can be written down directly. Go round once from $q_0=(a,x,z)$: the next points are $(y,b,z)$, $(y,x',c)$ and $(a,x',z')$, with $c=ab$. This defines a permutation $T_{a,b}:x\mapsto x'$ of~$Q$ by
\begin{equation}\label{eq-T}
ax=z,\quad yb=z,\quad yx'=c,\qquad\text{that is,}\qquad T_{a,b}(x)=\bigl((ax)/b\bigr)\ldiv(ab),
\end{equation}
and the hexagon condition at $(a,b,c)$ is $T_{a,b}^2=1$.

\begin{proposition}\label{prop-hex}
For a three-net $N$ the following are equivalent.
\begin{enumerate}
\item $N$ satisfies \HC.
\item In every coordinate loop, the left and the right inverse of each element agree.
\item Every coordinate loop is power-associative: the powers defined by $x^0=1$ and $x^{k+1}=x^kx$, $k\in\Z$, satisfy $x^ix^j=x^{i+j}$.
\item Any two points on a common line lie in a subset of $N$ that is, with the induced lines, the net of a cyclic group.
\end{enumerate}
\end{proposition}

The proof of the main implication uses the net of $\Z$, whose points are the vertices of the tiling of the plane by triangles. The hexagon condition says that a triangle of $N$ can be developed along this tiling without holonomy around a vertex.

\begin{proof}
(1)$\Leftrightarrow$(2). Let $R$ be the permutation that sends $x$ to its right inverse in the loop \eqref{eq-isotope}. Solving $(x/b)(a\ldiv R(x))=ab$ gives $R(x)=a\bigl((x/b)\ldiv(ab)\bigr)$. With $L_a(x)=ax$ this says $RL_a=L_aT_{a,b}$. The left inverse is $R^{-1}$, so the two inverses agree if and only if $R^2=1$, if and only if $T_{a,b}^2=1$.

(1)$\Rightarrow$(3),(4). Call three points of a net a \emph{triangle} if they are pairwise collinear, on lines of three different classes, and not all equal. Let $q,r$ be two distinct points on a line of class~$k$. There are exactly two triangles with the side $qr$: the third vertex is the intersection of the line of class $k+1$ through $q$ with the line of class $k+2$ through~$r$, or the other way round. So every triangle has one neighbour across each of its sides.

Let $\Lambda=\{(i,j,i+j)\}$ be the net of $\Z$. Its points, with the three directions of lines, are the vertices of the tiling of the plane by equilateral triangles. Let $p\ne q$ be two points of $N$ on a common line; after renaming, this line has class~2. Choose a small triangle of the tiling that contains $(0,0,0)$ and $(1,0,1)$, and map it to the corresponding triangle of $N$, with $(0,0,0)\mapsto p$ and $(1,0,1)\mapsto q$ and with classes preserved. Continue across sides, sending neighbours to neighbours. Two ways of passing from one triangle of the tiling to another differ by turns around vertices, because the plane is simply connected. Going round a vertex of the tiling corresponds in $N$ to going through six triangles around a point, and by the hexagon condition at this point one returns to the triangle from which one started. So the map is well defined. It sends points on a line of $\Lambda$ to points on a line of $N$ of the same class, and hence consists of three maps $f_k:\Z\to E_k$ with $(f_1(i),f_2(j),f_3(i+j))\in N$ for all $i,j$.

Take $p$ as the identity of the coordinate loop, so that the three classes are identified with one loop $L$ with identity $1$ and $f_1(0)=f_2(0)=f_3(0)=1$. Setting $j=0$ and $i=0$ shows $f_1=f_3=f_2$. Call this map $g$. Then $g(i)g(j)=g(i+j)$. If $q=(x,1,x)$, then $g(1)=x$, and $g(i)=x^i$ for all $i\in\Z$. This is (3). The image of $g$ is a subloop that is a homomorphic image of $\Z$, and its net contains $p$ and $q$. This is (4).

(3)$\Rightarrow$(2) is clear, since $x^{-1}x=1=xx^{-1}$. For (4)$\Rightarrow$(2), let $x$ be an element of the coordinate loop at $p$. The points $p=(1,1,1)$ and $(x,1,x)$ lie in the net of a cyclic group. The coordinate loop at $p$ of this smaller net is isotopic to a cyclic group and therefore isomorphic to it, and it contains $x$. So $x$ has a two-sided inverse.
\end{proof}

By (2) or (3), \HC\ passes to subnets and holds in a direct product of nets if and only if it holds in the factors. It holds for the net of a left Bol loop, since all isotopes of such a loop are left Bol loops, and left Bol loops are power-associative \cite{Pflugfelder}.

Extensions give many nets with \HC. Let $N_0$ be a net with the classes $E_1,E_2,E_3$, let $C$ be an abelian group, and let $h:N_0\to C$ be any map. We denote by $N_0\times_hC$ the net with the classes $E_i\times C$ and the points
\[
\bigl((x,r),\,(y,s),\,(z,\,r+s+h(x,y,z))\bigr),\qquad (x,y,z)\in N_0,\quad r,s\in C.
\]
If $N_0$ is the net of a quasigroup $Q_0$ and $h$ is written as a map $Q_0\times Q_0\to C$, then this is the net of $Q_0\times C$ with the product $(u,r)(v,s)=(uv,\,r+s+h(u,v))$.

\begin{proposition}\label{prop-extension}
The net $N_0\times_hC$ satisfies \HC\ if and only if $N_0$ does and
\begin{equation}\label{eq-alt}
h(q_0)-h(q_1)+h(q_2)-h(q_3)+h(q_4)-h(q_5)=0
\end{equation}
for the six points $q_0,\dots,q_5$ of every walk in Figure~\ref{fig-hex}, around every point $p$ of $N_0$. If $N_0$ is the net of an elementary abelian $2$-group, this is the case for every map~$h$.
\end{proposition}
\begin{proof}
Let $\alpha,\beta,\gamma$ be the second coordinates of three lines that meet in a point over $p$. We start from a point over $q_0$ on the line of class~1, whose line of class~2 has the second coordinate~$\xi$. Its line of class 3 has the second coordinate $\zeta=\alpha+\xi+h(q_0)$. At $q_1$ we find $\eta=\zeta-\beta-h(q_1)$ for the line of class~1, and at $q_2$ we find $\xi'=\gamma-\eta-h(q_2)$ for the next line of class~2. So going round once replaces $\xi$ by
\[
\xi'=(\beta+\gamma-\alpha)-\xi-\bigl(h(q_0)-h(q_1)+h(q_2)\bigr).
\]
The second time $q_0,q_1,q_2$ are replaced by $q_3,q_4,q_5$, and the final result is $\xi$ plus the left side of~\eqref{eq-alt}. In an elementary abelian $2$-group \eqref{eq-T} gives $T_{a,b}(x)=x$. So $q_{k+3}=q_k$, and the terms in \eqref{eq-alt} cancel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-many}\textup{(1)}]
Let $N_0$ be the net of $\F_2^{m-1}$ and $C=\F_2$. Since $N_0$ has $n^2/4$ points, there are $2^{n^2/4}$ maps~$h$. They give different Latin squares on the same set of $n$ symbols, and an isomorphism class of nets contains at most $6\,(n!)^3$ of these.
\end{proof}

Let $N_0$ be the net of $V=\F_2^2$. For a nonzero $s\in V$ and $0\ne c\in C$ put $h(s,s)=c$ and $h(u,v)=0$ for all other pairs. Then $V\times C$ is a loop. It is not associative, because for $x=(s,0)$ and $z=(t,0)$ with $t\notin\{0,s\}$ we have $(xx)z=(t,c)$ and $x(xz)=(t,0)$. A loop isotopic to a group is isomorphic to it, so the net is not the net of a group.

\begin{corollary}\label{cor-orders}
There are three-nets with \HC\ that are not nets of groups for every order $4m$ with $m\ge2$, and for every multiple of $7$ or of $10$.
\end{corollary}
\begin{proof}
For $4m$ take $C=\Z/m$ in the example. For multiples of $7$ and $10$ take products with cyclic groups of the net of the Fano plane and of the net of $L(S)$, where $S$ is the affine plane of order three (Corollary~\ref{cor-families}). In each case a subnet is not the net of a group, and subnets of nets of groups are nets of groups.
\end{proof}

\section{Steiner triple systems}\label{sec-steiner}

\begin{proof}[Proof of Theorem~\ref{thm-steiner}]
The nets of $Q(S)$ and $L(S)$ do not change when the three classes are permuted, since $xy=z$ implies $yx=z$ and $xz=y$ in both. In particular $z/b=zb$ and $a\ldiv z=az$, and \eqref{eq-T} becomes $T_{a,b}(x)=((ax)b)(ab)$.

Consider $Q(S)$ at the point $(a,a,a)$. Here $T_{a,a}(a)=a$. For $x\ne a$ we have $ax\neq a$ and $(ax)a=x$, so $T_{a,a}(x)=x*a$. Hence $T_{a,a}=R_a$ is an involution, in every Steiner triple system.

Consider $Q(S)$ at the point $(a,b,c)$ for a block $\{a,b,c\}$. On the block,
\[
T_{a,b}(a)=(a*b)*c=c,\qquad T_{a,b}(c)=(b*b)*c=a,\qquad T_{a,b}(b)=(c*b)*c=b,
\]
so $T_{a,b}^2=1$ there. A point $x$ outside the block stays outside under $R_a$, $R_b$ and $R_c$, and $T_{a,b}(x)=R_cR_bR_a(x)$. The hexagon condition at $(a,b,c)$ is therefore $(R_cR_bR_a)^2=1$ outside the block. This is the same as $(R_aR_bR_c)^2=1$. All points of the net are of one of the two kinds, so (1) and (3) are equivalent.

In $L(S)$ we have $u(ux)=x$ for all $u,x$. The points of the net with $a$, $b$ or $ab$ equal to $e$ have the form $(e,u,u)$, $(u,e,u)$ and $(u,u,e)$, and in all three cases $T_{a,b}(x)=(xu)u=x$. At the remaining points $\{a,b,c\}$ is a block. Then $\{e,a,b,c\}$ is a group of exponent two in which $abc=e$, and $T_{a,b}$ is the identity on it. Outside, $T_{a,b}=R_cR_bR_a$ as before. So (2) and (3) are equivalent.
\end{proof}

\begin{corollary}\label{cor-families}
Projective spaces over $\F_2$ and Hall triple systems are hexagonal.
\end{corollary}
\begin{proof}
On the nonzero vectors of an $\F_2$-vector space, with the blocks $\{a,b,a+b\}$, we have $R_a(x)=x+a$ for $x\ne a$, and $R_aR_bR_c(x)=x+a+b+c=x$ outside the block. In a Hall triple system, a block and a point outside it lie in a subsystem isomorphic to $\F_3^2$ with $x*y=-x-y$. There $a+b+c=0$ and $R_aR_bR_c(x)=-a+b-c-x=2b-x$, which is an involution.
\end{proof}

Let $S$ and $S'$ be Steiner triple systems. The products $Q(S)\times Q(S')$ and $L(S)\times L(S')$ are again a Steiner quasigroup and a Steiner loop. They define systems with $vv'$ and with $(v+1)(v'+1)-1$ points, if $S$ and $S'$ have $v$ and $v'$ points. Since \HC\ is compatible with products of nets, Theorem~\ref{thm-steiner} gives the following.

\begin{corollary}\label{cor-products}
Both products of $S$ and $S'$ are hexagonal if and only if $S$ and $S'$ are. If $v$ and $v'$ are numbers of points of finite hexagonal systems, then so are $vv'$ and $vv'+v+v'$.
\end{corollary}

The system with one point is allowed here; its Steiner loop has two elements, and the second product with it is the doubling construction $v\mapsto2v+1$. Starting from $3$, $7$ and $9$ one obtains for instance $15$, $19$, $21$, $27$, $31$, $39$, $43$, $45$ and $49$. The affine plane of order three, doubled, gives a hexagonal system with $19$ points. It is neither a projective space nor a Hall triple system, because it contains both Fano planes and affine planes.

\paragraph{Extensions of triple systems.} Let $B$ be a Steiner triple system and let $\varepsilon$ be a map from the set of its blocks to an abelian group. We write $x_i$ for a pair $(x,i)$. There are two ways to build a system that is fibred over~$B$.
\begin{enumerate}
\item[(Q)] Let $G$ be an abelian group and $F$ a Steiner triple system on the set $G$ for which all translations are automorphisms, and let $\varepsilon$ have values in~$G$. The system $F\times_\varepsilon B$ on the set $G\times B$ has the blocks $\{x_i,y_i,z_i\}$ with $i\in B$ and $\{x,y,z\}\in F$, and the blocks $\{x_i,y_j,z_k\}$ with $\{i,j,k\}\in B$ and $x+y+z=\varepsilon(\{i,j,k\})$.
\item[(L)] Let $\varepsilon$ have values in a vector space $A\ne0$ over~$\F_2$. Put $h(i,j)=\varepsilon(\{i,j,i*j\})$ for two different points $i,j$ of~$B$, and $h(u,v)=0$ if $u=e$, $v=e$ or $u=v$. With the product $(x,u)(y,v)=(x+y+h(u,v),uv)$ the set $A\times L(B)$ is a Steiner loop. We denote its triple system by $A\cdot_\varepsilon B$.
\end{enumerate}
If $F$ and $B$ have $g$ and $v$ points, these systems have $gv$ and $|A|(v+1)-1$ points. The doubling construction is $\F_2\cdot_0B$. The loops in (L) are the Steiner loops with a central subloop~$A$ and quotient $L(B)$. The nonzero central elements of a Steiner loop are called the \emph{Veblen points} of the system \cite{FalconeFigulaGalici}. If $B$ is a projective space over~$\F_2$, the loops in (L) are those of nilpotency class at most two \cite{GRRS}.

Let $\{i,j,k\}$ be a block of $B$ and $l$ a point outside it. The walk $l\mapsto k*l\mapsto j*(k*l)\mapsto i*(j*(k*l))\mapsto\cdots$ with six steps, in which $k,j,i,k,j,i$ act in turn, uses six blocks $b_1,\dots,b_6$ of~$B$. We put
\[
\partial\varepsilon(i,j,k;l)=\varepsilon(b_1)-\varepsilon(b_2)+\varepsilon(b_3)-\varepsilon(b_4)+\varepsilon(b_5)-\varepsilon(b_6).
\]

\begin{proposition}\label{prop-sts-ext}
Let $B$, $F$, $A$ and $\varepsilon$ be as in \textup{(Q)} and \textup{(L)}.
\begin{enumerate}
\item The system $F\times_\varepsilon B$ is hexagonal if and only if $F$ and $B$ are hexagonal and $\partial\varepsilon=0$.
\item The system $A\cdot_\varepsilon B$ is hexagonal if and only if $B$ is hexagonal and $\partial\varepsilon=0$.
\item If $B$ is a projective space over $\F_2$, then $\partial\varepsilon=0$ for every $\varepsilon$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) For $0\ne t\in G$ let $\sigma(t)$ be the third point of the block of $F$ through $0$ and $t$, and put $\tau(t)=\sigma(-t)$. Let $\{0,t,w\}$ be a block. By translation $\{-t,0,w-t\}$ and $\{-w,t-w,0\}$ are blocks as well. The first one gives $\tau(t)=w-t$ and the second one $\tau(w-t)=-w$, and $\tau(-w)=\sigma(w)=t$. So $\tau$ permutes the differences $t$, $w-t$, $-w$ cyclically, and $\tau^3=1$.

Consider a block $\{a_i,b_i,c_i\}$ in one fibre. For the points of this fibre the condition of Theorem~\ref{thm-steiner} is the condition for~$F$. Let $x_l$ be a point with $l\ne i$, and let $\delta=\varepsilon(\{i,l,i*l\})$. Then $R_{a_i}R_{b_i}R_{c_i}(x_l)=(\delta-a+b-c-x)_{i*l}$. Applying this twice gives $x_l$ again.

Consider a block $\{a_i,b_j,c_k\}$ with $\{i,j,k\}\in B$ and $a+b+c=\varepsilon(\{i,j,k\})$. If $l\notin\{i,j,k\}$, the first step is $x_l\mapsto(\varepsilon(b_1)-c-x)_{k*l}$. After six steps the contributions of $a$, $b$ and $c$ cancel, and $x$ is replaced by $x-\partial\varepsilon(i,j,k;l)$. So the condition for these points is that the walk in $B$ is closed and $\partial\varepsilon(i,j,k;l)=0$. For the points in the fibres over $i,j,k$ let $t\ne0$. Three steps are
\[
\begin{aligned}
(a+t)_i&\mapsto(b-t)_j\mapsto(b+\tau(t))_j\mapsto(c-\tau(t))_k,\\
(b+t)_j&\mapsto(a-t)_i\mapsto(c+t)_k\mapsto(b-t)_j,\\
(c+t)_k&\mapsto(c+\sigma(t))_k\mapsto(a-\sigma(t))_i\mapsto(a+\tau\sigma(t))_i.
\end{aligned}
\]
The second line is an involution. The first and the third line together send $(a+t)_i$ to $(a+\tau\sigma(-\tau(t)))_i=(a+\tau^3(t))_i=(a+t)_i$. Since $R_{a_i}R_{b_j}R_{c_k}$ exchanges the fibres over $i$ and $k$, without $a_i$ and $c_k$, its square is the identity on both. So these points give no condition.

(2) By Theorem~\ref{thm-steiner} the question is whether the net of the loop $A\times L(B)$ satisfies \HC. This net is $N_0\times_hA$, where $N_0$ is the net of~$L(B)$, and Proposition~\ref{prop-extension} applies. For the points $p=(i,j,i*j)$ of $N_0$ with $i\ne j$ in $B$ and the walks outside the block, the sums \eqref{eq-alt} are the elements $\partial\varepsilon$. In all other walks $T_{a,b}(x)=x$, by the proof of Theorem~\ref{thm-steiner}. So they go twice through the same three points, and \eqref{eq-alt} holds.

(3) In a projective space $i*(j*(k*l))=l$, by the proof of Corollary~\ref{cor-families}. So $b_4=b_1$, $b_5=b_2$, $b_6=b_3$, and the terms cancel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-many}\textup{(2)}]
Let $B$ be the projective space over $\F_2$ with $(v-1)/2=2^{m-1}-1$ points. It has $(v-1)(v-3)/24$ blocks. By Proposition~\ref{prop-sts-ext} the systems $\F_2\cdot_\varepsilon B$ are hexagonal. Different maps $\varepsilon$ give different systems on the same set of $v$ points, and an isomorphism class contains at most $v!$ of them.
\end{proof}

If $g$ is a map from $B$ to the group and $\varepsilon'(\{i,j,k\})=\varepsilon(\{i,j,k\})+g(i)+g(j)+g(k)$, then $x_i\mapsto(x+g(i))_i$ is an isomorphism from the system of $\varepsilon$ to the system of $\varepsilon'$. Take for $B$ the Fano plane $P$. The matrix of incidence of points and lines has rank $4$ over $\F_2$ and rank $6$ over $\F_3$. So modulo the change from $\varepsilon$ to $\varepsilon'$ the maps $\varepsilon$ form a group $\F_2^3$ or $\F_3$. The nonzero elements of the first group are permuted transitively by the collineations of~$P$, and those of the second one are exchanged by $x_i\mapsto(-x)_i$. Hence for $A=\F_2$ and for $G=\Z/3$ there are two systems each, one with $\varepsilon=0$ and one other. Table~\ref{tab-sts} contains all of them.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rlr@{\qquad}rlr@{}}
\toprule
$v$&system&$|\mathrm{Aut}|$&$v$&system&$|\mathrm{Aut}|$\\\midrule
3&$T$, one block&6&19&$\F_2\cdot_0(T\times_0T)$&432\\
7&$P=\F_2\cdot_0T$, Fano plane&168&21&$T\times_0P$&1008\\
9&$T\times_0T$, affine plane of order three&432&21&$T\times_\varepsilon P$, $\varepsilon\not\sim0$&504\\
15&$\F_2\cdot_0P$, projective space&20160&21&$P\times_0T$, with $P$ on $\Z/7$&882\\
15&$\F_2\cdot_\varepsilon P$, $\varepsilon\not\sim0$&192\\
\bottomrule
\end{tabular}
\caption{The hexagonal Steiner triple systems with $3\le v\le21$ points. The system $T$ is taken on the group $\Z/3$, and $P$ as the translates of $\{0,1,3\}$ in $\Z/7$.}\label{tab-sts}
\end{table}

\begin{remark}\label{rem-31}
A hexagonal system with $31$ points and a Veblen point has the form $\F_2\cdot_\varepsilon B$, where $B$ is one of the two hexagonal systems with $15$ points. There are $1276$ such systems up to isomorphism. For the projective space $B$ the maps $\varepsilon$ form $2^{24}$ classes, and these form $1240$ orbits under $\mathrm{GL}_4(\F_2)$ \cite[Section~4]{FilipponeGalici}. Two of the orbits belong to loops with a larger centre, namely the orbit of $0$ and that of the loop $\F_2\times L$, where $L$ is the loop of the second system with $15$ points. This leaves $1238$ systems with exactly one Veblen point. The table in the arXiv version of \cite{FilipponeGalici} has the smaller number $278$. But it is also proved there that only two systems with $31$ points have exactly three Veblen points. Each of them has at most three quotients by a Veblen point, so together with the projective space they account for at most seven of the $1240$ orbits. For the other system $B$ the condition $\partial\varepsilon=0$ leaves $2^9$ classes in $37$ orbits, and two of these belong to loops with a larger centre. The total is $1238+35+2+1=1276$.
\end{remark}

The hexagonal systems whose nets have the stronger property of Bol are the two classical families.

\begin{proposition}\label{prop-bol}
The net of $L(S)$ is a Bol net if and only if $S$ is a projective space over $\F_2$. The net of $Q(S)$ is a Bol net if and only if $S$ is a Hall triple system.
\end{proposition}
\begin{proof}
A net is a Bol net if, for some order of the classes, its coordinate loops are left Bol loops. The two nets have all permutations of the classes as symmetries, so in this case all their coordinate loops are left Bol for the given order of the classes. Commutative left Bol loops are Moufang loops. We use two facts about a commutative Moufang loop \cite{Bruck}: its cubes lie in the nucleus, and any two elements generate a group.

The loop $L(S)$ is commutative with $x^3=x$. If it is a Moufang loop, then it is its own nucleus, so it is a group of exponent two. So $S$ is a projective space. The converse is clear.

Fix $o\in S$. The coordinate loop of $Q(S)$ at $(o,o,o)$ is $x+y=(o*x)*(o*y)$, with identity $o$. It is commutative, and
\begin{equation}\label{eq-cml}
2x=o*x,\qquad 3x=o,\qquad x*y=2x+2y=-x-y .
\end{equation}
If the net is a Bol net, this loop is a commutative Moufang loop, and two elements $x,y$ that do not lie on a block with $o$ generate a group $\F_3^2$. By \eqref{eq-cml} this group is a subsystem of $S$, an affine plane of order three. As $o$ was arbitrary, $S$ is a Hall triple system. Conversely let $S$ be a Hall triple system. Then $x*(y*z)=(x*y)*(x*z)$ for all $x,y,z$, since it holds in affine planes. Hence
\[
(x+y)+(x+z)=\bigl(o*((o*x)*(o*y))\bigr)*\bigl(o*((o*x)*(o*z))\bigr)=(x*y)*(x*z)=x*(y*z),
\]
and in the same way $(x+x)+(y+z)=x*(y*z)$. The identity $(x+y)+(x+z)=(x+x)+(y+z)$ characterises commutative Moufang loops \cite{Bruck}. The coordinate loops at all points are isotopic to this one, hence Bol.
\end{proof}

For projective spaces the failure of the Bol condition in the net of $Q(S)$ can be seen in every coordinate loop, and already in the alternative law. For the Fano plane this is the last assertion of Theorem~\ref{thm-main}.

\begin{proposition}\label{prop-alternative}
Let $S$ be a projective space over $\F_2$ of dimension at least two. No coordinate loop of the net of $Q(S)$ is left alternative or right alternative, for any order of the three classes.
\end{proposition}
\begin{proof}
The net has all permutations of the classes as symmetries, so we may keep their order. Exchanging the first two classes turns the loop at $(a,b,c)$ into the opposite of the loop at $(b,a,c)$, so it is enough to treat left alternativity. Let $V$ be the vector space whose nonzero vectors are the points. It has dimension at least three. We use \eqref{eq-isotope} in the form $x\circ y=(x*b)*(a*y)$.

\emph{The loop at $(a,a,a)$.} For $x\ne a$ we have $a*x=a+x$. Hence $x\circ x=a+x$, and $x\circ y=x+y$ for $x\ne y$, both different from~$a$. Let $x\neq a$ and $z\notin\{a,x,a+x\}$. Then $x\circ z=x+z$ is different from $a$ and $x$, so $x\circ(x\circ z)=z$, whereas $(x\circ x)\circ z=(a+x)\circ z=a+x+z\ne z$.

\emph{The loop at $(a,b,c)$ with $c=a+b$.} Its identity is $c$. Let $x\notin\{a,b,c\}$. Then $x\circ x=(x+b)*(a+x)=a+b=c$, so left alternativity would give $x\circ(x\circ z)=z$ for all $z$. Take $z=x+c$. Then $a*z=x+b$ and $x\circ z=(x+b)*(x+b)=x+b$. Next $a*(x+b)=x+c$ and $x\circ(x+b)=(x+b)*(x+c)=b+c=a$. So $x\circ(x\circ z)=a\ne z$, because $x\ne b$.
\end{proof}

\begin{remark}\label{rem-torus}
The condition on a block $\{a,b,c\}$ of a finite system has a geometric form. Join each point $x$ outside the block to $R_a(x)$, $R_b(x)$ and $R_c(x)$ by edges of three colours. This is a cubic graph on $v-3$ points, and the condition says that each walk with the colours $a,b,c,a,b,c$ is closed. The group with generators $a,b,c$ and relations $a^2=b^2=c^2=(abc)^2=1$ is the group of translations and half-turns of the honeycomb tiling and permutes its vertices simply transitively. So each component of the graph is a quotient of the honeycomb. It is a map with hexagonal faces on the torus if $R_aR_bR_c$ has no fixed point in the component. Otherwise it is a map on the sphere with four triangles and otherwise hexagons. In the Fano plane the four points outside a line form the tetrahedron, and in the affine plane of order three the six points outside a line form the graph $K_{3,3}$ on the torus.
\end{remark}

\section{Small orders}\label{sec-small}

Theorem~\ref{thm-main} for $n\le7$ can be checked by counting. A Latin square is \emph{reduced} if its first row and its first column are in the natural order. Let $\Par(N)$ be the group of all isomorphisms of a net $N$ to itself, including those that permute the classes. A net of order $n$ comes from $6\,(n!)^3/|\Par(N)|$ Latin squares on fixed symbols, and $n!\,(n-1)!$ of these belong to each reduced one. So $N$ accounts for
\begin{equation}\label{eq-count}
\frac{6\,n\cdot n!}{|\Par(N)|}
\end{equation}
reduced squares. For the net of a group $G$ we have $|\Par(N)|=6n^2|\Aut G|$.

\begin{proof}[Proof of Theorem~\ref{thm-main}]
For $n\le3$ every net is the net of a group, and for $n=4$ the two nets are the nets of the two groups. For $n=5,6,7$ there are $56$, $9408$ and $16{,}942{,}080$ reduced Latin squares \cite{McKay}. A program that generates all of them and tests the hexagon condition at each point, by walking round, finds that $6$, $80$ and $330$ of them satisfy it.

By \eqref{eq-count} the cyclic group of order five accounts for $6$ squares, and the two groups of order six account for $60+20=80$. This proves (1). The cyclic group of order seven accounts for $120$ squares. The net of $Q(S)$ for the Fano plane $S$ satisfies \HC\ by Corollary~\ref{cor-families}. An isomorphism of this net to itself that fixes the classes is given by three permutations $\alpha,\beta,\gamma$ of $S$ with $\alpha(x)*\beta(y)=\gamma(x*y)$. It carries the coordinate loop at a point to the coordinate loop at the image point. In the loops at the seven points $(a,a,a)$ there are six elements of order three, and in the loops at the other points only two. So the isomorphism preserves the set of points $(a,a,a)$, which means $\alpha=\beta=\gamma$, an automorphism of the plane. Hence $|\Par|=6\cdot168=1008$, and the net accounts for $210$ squares. Since $120+210=330$, there is no other net. The assertion on alternative loops is Proposition~\ref{prop-alternative}, and a left Bol loop is left alternative.
\end{proof}

In the proof we used the orders of elements in the coordinate loops of the Fano net. At $(a,a,a)$ we have $x\circ x=a+x$ and $x\circ(x\circ x)=a$, so all six elements different from the identity have order three. At $(a,b,a+b)$ the four elements outside the line have order two, as in the proof of Proposition~\ref{prop-alternative}, and the other two generate a group of order three.

For larger orders we use that \HC\ couples the rows of the Latin square strongly. Let $A$ and $Y$ be two rows, regarded as permutations of columns to symbols. For each column $b$ put $c=A(b)$, $z=Y(b)$, $x=A^{-1}(z)$, and let $x'$ and $z'$ be given by $Y(x')=c$ and $z'=A(x')$. Then the hexagon condition at the point in row $A$ and column $b$ says that the row with symbol $z'$ in column $b$ is the row with symbol $c$ in column $x$. Two complete rows therefore link the remaining cells in pairs that lie in a common row. A search row by row that follows these links is very short. We normalise the first row, and the second row for each cycle type of the permutation $YA^{-1}$, and we require that the first two rows have the least cycle type among all pairs of rows. The squares that are found are sorted by a canonical form over the six orders of the classes, the $n^2$ coordinate loops and the shortest generating sequences of each loop.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}rrl>{\ttfamily\raggedright\arraybackslash}p{.74\textwidth}@{}}
\toprule
$n$&$|\Par|$&&\normalfont rows of a coordinate loop with identity $0$\\\midrule
7&1008&--&0123456 1032564 2301645 3456120 4265031 5614302 6540213\\
8&576&--&01234567 10325476 23016745 32147650 45670123 54761032 67452301 76503214\\
8&256&Bol&01234567 10325476 23016745 32457601 45670123 54761032 67102354 76543210\\
8&192&--&01234567 10325476 23046715 32457601 45670123 54761032 67102354 76513240\\
8&192&--&01234567 10326745 23057614 34105276 46710352 57643021 62571403 75462130\\
8&192&--&01234567 10326745 23057614 34501276 46710352 57643021 62175403 75462130\\
8&256&Bol&01234567 10326745 23465071 35147620 46570213 57012436 64751302 72603154\\
8&576&--&01234567 10356742 23415076 35647120 46570213 57062431 64721305 72103654\\
10&48&--&0123456789 1032547698 2301795846 3456180927 4278069135\newline 5719308264 6590813472 7684921053 8947632501 9865274310\\
10&288&--&0123456789 1032564978 2301645897 3214789056 4567098321\newline 5648907132 6459870213 7980312465 8795231604 9876123540\\
10&2592&--&0123456789 1034267598 2305618947 3450789126 4267091835\newline 5618902374 6789120453 7591834062 8942375601 9876543210\\
\bottomrule
\end{tabular}
\caption{The nets with \HC\ of order at most eleven that are not nets of groups, up to isomorphism. The net of order seven is that of the Fano plane. The example after Proposition~\ref{prop-extension} with $C=\F_2$ is the first net of order eight, and the net of $L(S)$ for the affine plane $S$ of order three is the last net of order ten.}\label{tab-nets}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm-small}]
The search finds the numbers of nets in the table. Table~\ref{tab-nets} lists a coordinate loop of each net that is not the net of a group, with the order of $\Par(N)$. As a check, a second search without the normalisation of the second row counts all reduced squares with \HC. It finds $4$, $6$, $80$, $330$, $54{,}840$ and $7560$ squares for $n=4,\dots,9$, in agreement with the sums of \eqref{eq-count} over the nets found. A third check covers all orders. For each of the six orders of the classes of a net $N$ let $T$ be the least cycle type of a pair of rows, and let $m$ be the number of ordered pairs of rows that have this type. Let $z_T$ be the order of the centraliser of a permutation of type~$T$. Counting the labelled copies of $N$ shows that the run for the type $T$ finds $N$ exactly $\sum mz_T/|\Par(N)|$ times, where the sum is over the orders of the classes with least type~$T$. For $4\le n\le11$ and every cycle type, the number of squares found is the sum of these numbers over the nets in the table. The two Bol nets of order eight agree with the two isotopy classes of non-associative Bol loops of that order \cite{Nagy}. All nets of order eight with \HC\ except the net of the cyclic group are nets of central extensions of $\F_2^2$ by $\F_2$ as in Proposition~\ref{prop-extension}: the $512$ maps $h$ with $h(u,0)=h(0,v)=0$ give the other eleven.

For Steiner triple systems we fix a block $\{a,b,c\}$ and the cycle type of $R_aR_b$ on the other points, and complete the system block by block. Each time five of the six steps of a walk $x\mapsto(R_aR_bR_c)^2x$ are known, the sixth step gives a new block or a contradiction. Systems are compared by a canonical form over generating triples of points. The search finds the systems of Table~\ref{tab-sts}. The number of solutions for each cycle type was again compared with the number that follows from the automorphism groups, and they agree.
\end{proof}

The programs and their output are in the ancillary files.

\begin{question}
For which orders is there a three-net with \HC\ that is not the net of a group? By Corollary~\ref{cor-orders}, Proposition~\ref{prop-alternative} and Theorem~\ref{thm-small} the answer is yes for $7$, $8$, $10$, $12$, $14$, $15$, $16$, and no for $n\le6$, $n=9$ and $n=11$. The first open order is~$13$.
\end{question}

\begin{question}
Is every finite hexagonal Steiner triple system obtained from the system with one point by the extensions of Proposition~\ref{prop-sts-ext}? In particular, is there none with $25$ points? By Table~\ref{tab-sts} the answer to the first question is yes up to $21$ points. It is also yes for the systems with at most $57$ points that have a cyclic group of automorphisms permuting the points simply transitively. A program finds that these are $T$, the projective spaces with $7$, $15$ and $31$ points, and the three systems with $21$ points.
\end{question}

\begin{question}
Is the number of three-nets of order $n$ with \HC\ at most $2^{O(n^2)}$? The number of all Latin squares of order $n$ is $n^{n^2(1+o(1))}$.
\end{question}

\section{Where the results come from}\label{sec-origin}

Grothendieck's condition and question are in cote~74 of the Montpellier notes, scans 9 to~13. The equivalence (1)$\Leftrightarrow$(2) of Proposition~\ref{prop-hex}, with the formula for $T_{a,b}$, Proposition~\ref{prop-extension} for the net $N_0$ of $\F_2^2$, and the example of order eight after it, with a proof that none of its coordinate loops is left alternative, were found by GPT-6 Astra (OpenAI, ChatGPT Pro mode) in two runs on 20 and 30 November 2026. Claude Opus~5.5 (Anthropic, effort max) checked that text on 30 November 2026 and confirmed the example with a program. These results are also in Book~IV of our series on Grothendieck's work \cite{BookIV}.

On 3 January 2027 Claude Opus~5.6 (Anthropic, effort max, in Claude Code) recognised the condition as the hexagon condition, wrote the programs, found the Fano net in their output, proved Theorems~\ref{thm-main}, \ref{thm-steiner} and~\ref{thm-many}, Propositions~\ref{prop-extension}, \ref{prop-sts-ext}, \ref{prop-bol} and~\ref{prop-alternative} and the corollaries, and wrote this text. Beyond what is in the cited literature, the mathematics here has not yet been reviewed in full by a human reader. To the extent that rights exist in this text, they are dedicated to the public domain under CC0~1.0.

\end{document}